\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\E}{\mathbb E}
\newcommand{\Q}{\mathbb Q}

\title{The Action Gambler: Explicit Optimal Strategies\\and Galois Obstructions}
\author{Christopher D. Long}
\date{15 December 2026}
\hypersetup{pdftitle={The Action Gambler: Explicit Optimal Strategies and Galois Obstructions},
 pdfauthor={Christopher D. Long},pdfkeywords={action gambler, exponential utility, optimal wagering, Galois theory}}
\begin{document}
\maketitle
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\begin{abstract}
Hartvigsen asked for a closed-form strategy for a gambler who must wager at least the initial bankroll over a fixed number of rounds. We solve the problem for exponential utility at every win probability. The optimal terminal wealth is the positive part of an affine function of the win count. Either equal wagers are optimal or removing the wagering requirement gives no improvement. For any fixed horizon of at least three rounds, this alternative for all bankrolls and probabilities characterizes exponential utility up to positive affine transformations. Two rounds do not suffice. We also give sharp obstructions to formulas by radicals. The optimal first wager can be insoluble by radicals in four rounds for shifted logarithmic utility and in three rounds for power utility with exponent \(2/3\). The examples yield Galois groups \(S_5\) over \(\mathbb Q\) and \(S_6\) over \(\mathbb Q(\sqrt[3]{2})\), respectively.
\end{abstract}

\section{The problem and the results}
A gambler starts with \(B>0\) and faces \(n\ge1\) independent even-money bets. Before round \(i\), the gambler chooses a stake \(x_i\) using the previous outcomes. Write \(R_i=1\) with probability \(p\) and \(R_i=-1\) otherwise. The problem is to maximize \(\E U(W_n)\) subject to
\begin{equation}\label{game}
 W_0=B,\qquad 0\le x_i\le W_{i-1},\qquad W_i=W_{i-1}+R_ix_i,\qquad
 \sum_{i=1}^n x_i\ge A
\end{equation}
on every outcome path, where \(0\le A\le B\). The sum of stakes is the \emph{action}. We call the problem with \(A=0\) the free problem. It retains the bankroll and nonnegativity restrictions.

Hartvigsen \cite[Theorem 1 and Section 5]{H} characterized when equal stakes \(A/n\) are optimal. In his original problem \(A=B\). In Section 7 he asked for a closed form for one common utility at all win probabilities and singled out shifted logarithmic and power utilities as candidates. Cetinkaya and Parlar \cite{CP} had treated the free problem for the shifted logarithm.

We answer Hartvigsen's question with the exponential utility of his Example 3. Theorem~\ref{main} gives every stake. The method of optimizing terminal wealth and then replicating it has a long history in portfolio theory, including Pliska \cite{Pliska}. Here the extra step is to verify a lower bound on cumulative wagering along every path. For a convex increasing payoff in the win count, the all-loss path simultaneously minimizes every stake. This fact also explains when a simple relaxation works for logarithms and powers.

Theorem~\ref{char} characterizes the utilities for which equal betting and free optimality together cover all probabilities. The two algebraic examples in Theorems~\ref{logth} and~\ref{powth} then show how complicated a first wager can be outside this class. For related Galois obstructions in geometric optimization see Bajaj \cite{Bajaj}. We allow arithmetic, comparisons and root extractions over the input field, including complex intermediate values.

\section{The exponential strategy}
Write \(z_+=\max\{z,0\}\), and let \(K\) count the wins. In this section \(y_k\) denotes wealth after exactly \(k\) wins at the end of the game.

\begin{theorem}\label{main}
For \(U(y)=-e^{-\gamma y}\), \(\gamma>0\), and \(0<p<1\), put
\[
 d=\max\left\{\frac{2A}{n},\frac1\gamma\log\frac p{1-p}\right\},\qquad
 c=\min_{0\le m\le n}
 \frac{2^nB-d\sum_{k=m}^n k\binom nk}{\sum_{k=m}^n\binom nk}.
\]
The unique optimum ends with \(y_k=(c+dk)_+\) after \(k\) wins. With \(k\) past wins and \(r\ge1\) bets left, stake
\[
 \boxed{\displaystyle x_{r,k}=2^{-r}\sum_{j=0}^{r-1}\binom{r-1}j
                         (y_{k+j+1}-y_{k+j}).}
\]
The value is \(\E U(y_K)\) for \(K\sim{\rm Bin}(n,p)\). At \(p=0\) bet \(A/n\) each time. At \(p=1\) bet the whole current bankroll each time.
\end{theorem}

The minimum over tails is explicit. The sum \(\sum_k\binom nk(c+dk)_+\) is the maximum of zero and the untruncated sums over upper tails. The stated \(c\) therefore makes this sum \(2^nB\). The formula requires no equation solving. Backward averaging gives the entire table in \(O(n^2)\) operations.

For \(A=B\) the strategy bets \(B/n\) up to \(p=(1+e^{-2\gamma B/n})^{-1}\). Above this threshold the value equals that of the problem with no action constraint. Even then, the bankroll limit matters. If \(d\ge 2^nB\), only the all-win leaf pays, and the gambler bets everything at every round.

\paragraph{Example.}
Take \(B=A=1000,\ n=3,\ \gamma=0.001,\ p=0.9\) as in \cite[Table 2]{H}.
Here \(d=1000\log 9\), and the terminal payoffs are
\(0,0,2000-d/4,2000+3d/4\).
The first stake is \(500+d/16\), approximately \(637.33\). This differs slightly from the numerical value \(636.5\) reported in that table. After one loss the next stake is \(500-d/16\). A second loss leaves nothing to bet. The first two stakes sum to 1000 on that path.

\subsection{Replication and proof}

Write \(P\) for the true law and \(Q\) for the fair-coin law. The wealth process under \(Q\) is a martingale. Consequently every attainable terminal wealth \(Y\) has \(\E_QY=B\), and wealth at any node must equal the fair average of its descendant payoffs. Conversely, assign nonnegative payoffs of fair mean \(B\). If the win child's average is at least the loss child's at every node, half their difference is a legal stake and replicates the payoffs. This also proves uniqueness of replication.

\begin{lemma}\label{conv}
For a nonnegative increasing sequence \(y_0,\ldots,y_n\) of fair mean \(B\) with nondecreasing first differences, the minimum total action of its replicating strategy is \(B-y_0\).
\end{lemma}
\begin{proof}
Here and below increasing permits equality. Half the difference of the two child averages gives the displayed stake in Theorem~\ref{main}. It is nonnegative and nondecreasing in \(k\) at each date. On the all-loss path every stake is thus as small as possible, and their sum telescopes to \(B-y_0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Suppose first \(\log(p/(1-p))\le 2\gamma A/n\). The formula has \(c=B-A\) and gives the constant stake \(A/n\). For any feasible strategy \(x_i\), with returns \(R_i=\pm1\), write
\[
 g(x)=p e^{-\gamma x}+(1-p)e^{\gamma x},\qquad
 L=\prod_{i=1}^n \frac{e^{-\gamma R_i x_i}}{g(x_i)} .
\]
Successive conditioning gives \(\E_P L=1\). The function \(\log g\) is convex on \(\mathbb R\) and nondecreasing on \([A/n,\infty)\). On each path Jensen's inequality gives \(\prod_i g(x_i)\ge g(A/n)^n\). Hence
\[
 \E_P e^{-\gamma Y}=e^{-\gamma B}\E_P\left[L\prod_i g(x_i)\right]
 \ \ge\ e^{-\gamma B}g(A/n)^n,
\]
with equality for constant stakes.

Now assume \(\log(p/(1-p))\ge 2\gamma A/n\). Let \(Y^*=y_K\) and \(Z=dP/dQ=2^n(1-p)^n e^{\gamma dK}\).
Then \(ZU'(Y^*)\) equals \(\lambda=2^n(1-p)^n\gamma e^{-\gamma c}\) on positive payoffs and is at most \(\lambda\) on zero payoffs. For every \(Y\ge0\) with fair mean \(B\), concavity gives
\[
 \E_P[U(Y)-U(Y^*)]\le \E_Q[ZU'(Y^*)(Y-Y^*)]
 \le\lambda\E_Q[Y-Y^*]=0.
\]
The sequence is convex and increasing. The tail \(m=0\) gives \(c\le B-nd/2\le B-A\). Lemma~\ref{conv} proves feasibility. The feasible node stakes form a convex set since all constraints in \eqref{game} are linear. Strict concavity, full support and unique replication give uniqueness in both cases. At the endpoints the all-loss path must spend at least \(A\), and wealth can at most double per win, proving the remaining assertions.
\end{proof}

\paragraph{Monotonicity.}
For \(0<p<1\) the first stake is nondecreasing in \(p\), as suggested by \cite[Section 4.2]{H}. Indeed, it equals \(\E_Q[(2K/n-1)y_K]\) by conditioning on the first outcome given \(K\). On an interval of constant positive support \(T=\{k:y_k>0\}\), differentiating the budget yields \(dc/dd=-\E_Q[K\mid K\in T]\). The derivative of the stake in \(d\) is therefore
\(\tfrac2n Q(K\in T)\operatorname{Var}_Q(K\mid K\in T)\ge0\).
Continuity joins the intervals.

\subsection{Different probabilities and a common payoff ratio}

The same proof allows independent rounds with distinct probabilities \(0<p_i<1\) and net return \(b>0\) per unit on a win, \(-1\) on a loss. Write
\[
 h_i=\frac{1}{\gamma(1+b)}\log\frac{bp_i}{1-p_i},
 \qquad S=\sum_i(h_i)_+,\qquad q=\frac1{1+b}.
\]

\begin{theorem}
If \(S\le A\), use the deterministic stakes \(x_i=(h_i+\eta)_+\). For \(A>0\), ordering \(h_{(1)}\ge\cdots\ge h_{(n)}\), take
\[
 \eta=\min_{1\le j\le n}\frac{A-\sum_{i=1}^j h_{(i)}}{j}.
\]
For \(A=0=S\), take zero stakes.

If \(S>A\), give \(Q\) independent win probabilities \(q_i=\min(p_i,q)\). Set \(V=(1+b)\sum_i(h_i)_+\mathbf{1}_{\{i\ {\rm wins}\}}\). Replicate
\[
 Y^*=(c+V)_+,\qquad
 c=\min_{v\in {\rm supp}(V)}\frac{B-\E_Q[V\mathbf{1}_{\{V\ge v\}}]}{Q(V\ge v)}.
\]
At each node take the win child mean minus the loss child mean under \(Q\), divided by \(1+b\). These strategies are optimal for exponential utility.
\end{theorem}

\begin{proof}
In the first case the upper-tail calculation gives \(\eta\ge0\) and total stake \(A\). The stakes are affordable since \(A\le B\). Put \(g_i(x)=p_i e^{-\gamma b x}+(1-p_i)e^{\gamma x}\). The derivative of \(\log g_i\) is
\[
 \gamma\frac{1-e^{-\gamma(1+b)(x-h_i)}}{1+b^{-1}e^{-\gamma(1+b)(x-h_i)}}.
\]
Indeed, \(p_i e^{-\gamma(1+b)x}/(1-p_i)=b^{-1}e^{-\gamma(1+b)(x-h_i)}\). The derivative is increasing in \(x-h_i\). It is a common nonnegative number at the positive prescribed stakes and at least that number at the zero stakes. Supporting lines thus minimize \(\sum_i\log g_i\) among all nonnegative vectors with sum at least \(A\). When \(S=A=0\) each derivative at zero is nonnegative. The product argument in the proof of Theorem~\ref{main} proves optimality against adaptive play.

In the second case any legal wealth is a \(Q\)-supermartingale, and \(dP/dQ\) is proportional to \(e^{\gamma V}\). The same tangent bound applies since \(\E_QY^*=B\) and \(\E_QY\le B\). Where \(q_i<q\), the two child means coincide and the stake is zero. Else the \(Q\)-average is the parent wealth at fair odds, giving exact replication. The positive part is convex, so the child difference is nondecreasing in past accumulated \(V\). Thus the all-loss path again minimizes action. Since \(\E_Q V=S\), we have \(c\le B-S\), giving action \(B-c_+\ge A\).
\end{proof}

\noindent Distinct probabilities can produce exponentially many values of \(V\). The quadratic running time in Theorem~\ref{main} uses identical rounds.

\section{A characterization using just three rounds}

Fix a horizon \(n\) and set \(A=B\). Consider the following property for every \(B>0\) and \(0<p<1\).
\begin{quote}
Either equal stakes are optimal or the constrained and free values agree.
\end{quote}
The second condition says exactly that some free optimizer meets the action requirement, since the two strategy sets are compact. For exponential utility the two regimes meet at the equality threshold in Theorem~\ref{main}. We now prove a converse. The usual differential measure of absolute risk aversion is \(-U''/U'\) \cite{Pratt}. The converse requires no second derivative.

\begin{theorem}\label{char}
Suppose \(U\) is continuous, strictly increasing and strictly concave on \([0,\infty)\), with continuous positive derivative on \((0,\infty)\). For any one fixed \(n\ge3\), the stated property holds if and only if
\[
 U(y)=a-c e^{-\gamma y}\qquad(c,\gamma>0).
\]
For \(n=2\) it holds precisely when \(U'(0+)<\infty\) and
\begin{equation}\label{double}
 U'(x)^2\ge U'(0+)U'(2x)\qquad(x>0).
\end{equation}
In particular the utility \(U(y)=\int_0^y e^{-s^2}\,ds\) passes the two-round test.
\end{theorem}

\begin{proof}
Fix \(B\) and \(n\ge2\). The sets of probabilities for which the two alternatives hold are closed in \([0,1]\), by continuity of the maxima over fixed compact sets of node stakes. At \(p=0\) free optimality is impossible under full action, and at \(p=1\) equal stakes are strictly inferior to betting everything. Since the two sets cover the interval, connectedness gives an interior \(p\) at which equal stakes are freely optimal.

Put \(x=2B/n\) and \(t=p/(1-p)\) at this intersection. After \(k\) wins in the first \(n-1\) rounds the final stake \(x/2\) is interior for \(k\ge1\). With no wins it is at the upper boundary. Varying just this stake gives
\begin{equation}\label{intersect}
 tU'((k+1)x)=U'(kx)\quad(1\le k<n),\qquad
 tU'(x)\ge U'(0+).
\end{equation}
Thus \(U'(0+)\) is finite, even though we allowed an infinite right derivative. Eliminating \(t\) gives \eqref{double} for all \(x\).

For \(n\ge3\) use the first two equalities of \eqref{intersect}. Set
\(g(x)=\log(U'(0+)/U'(x))\). Then \(g\) is continuous and strictly increasing, \(g(0)=0\), and
\[
 g(2x)\ge 2g(x),\qquad 2g(2x)=g(x)+g(3x).
\]
Consequently \(h(x)=g(x)/x\) on the positive half-line satisfies
\begin{equation}\label{harmonic}
 h(2x)\ge h(x),\qquad h(x)=\tfrac14 h(x/2)+\tfrac34 h(3x/2).
\end{equation}
The first relation bounds \(h\) on \((0,1]\) by its maximum on \([1,2]\). For the other end start at 1 and successively multiply by independent factors \(1/2,3/2\) with probabilities \(1/4,3/4\). Write \(X_j\) for the product. The mean log increment is \(\frac14\log(27/16)>0\), so the first crossing \(\tau\) of any level \(M>1\) is almost surely finite. The process \(h(X_j)\) is a nonnegative martingale. Stopping at \(\tau\wedge j\) and using Fatou's lemma gives
\[
 h(1)\ge \E h(X_\tau)\ge \frac{g(M)}{3M/2}=\tfrac23 h(M).
\]
Here the overshoot is bounded by a factor \(3/2\).

We finish with the abelian bounded harmonic function argument \cite[Theorem 9.24]{LP}. Start the same walk at any \(x>0\). Boundedness of the martingale makes the expected square of its next increment tend to zero. In particular
\(\E [(h(X_j/2)-h(X_j))^2]\to0\). But the expectation of this difference before squaring is \(h(x/2)-h(x)\), by \eqref{harmonic} and commutation of the multipliers. Thus \(h(x/2)=h(x)=h(3x/2)\). The group generated by these factors is dense in \((0,\infty)\) since \(\log 2/\log 3\) is irrational. Continuity makes \(h\) constant. Integration of \(U'(x)=U'(0+)e^{-\gamma x}\) now proves necessity, and Theorem~\ref{main} gives sufficiency.

For two rounds suppose \eqref{double} holds. Write \(t_0=U'(B)/U'(2B)\). For \(t\le t_0\) equal betting is optimal by Hartvigsen \cite[Theorem 1]{H}. For \(t>t_0\) take terminal payoffs in loss-first order
\((0,z,z,4B-2z)\), choosing \(z\) to maximize \(2U(z)+tU(4B-2z)\) on \([0,B]\). The derivative at \(B\) is negative, so \(z<B\). If \(z>0\), the three positive leaves have common weighted marginal
\(tU'(z)=t^2U'(4B-2z)\ge t_0U'(B)\ge U'(0+)\).
If \(z=0\), the one-sided condition gives \(t^2U'(4B)\ge tU'(0+)>U'(0+)\).
In either case the supporting line argument of Theorem~\ref{main} proves free optimality under the fair budget alone. Lemma~\ref{conv} gives full action. The example has \(U'(x)=e^{-x^2}\), which satisfies \eqref{double} strictly.
\end{proof}

\section{Terminal payoffs and two binding constraints}\label{cert}
Return to even money and \(A=B\). Label the terminal payoffs \(y_j\) by binary words in numerical order (loss \(0\), win \(1\)), writing \(k(j)\) for the number of wins. Necessarily \(y_0=0\). For \(p>1/2\) write \(t=p/(1-p)\). Relax the problem to \(y_j\ge0\), \(y_0=0\), \(\sum_j y_j=2^nB\). For \(j>0\), the optimum depends only on \(k=k(j)\) and is
\[
 Y_k=\begin{cases}
 C t^{(k-1)/(1-\alpha)} & U(y)=y^\alpha,\quad 0<\alpha<1,\\
 (C t^{k-1}-a)_+ & U(y)=\log(a+y),\quad a>0 .
 \end{cases}
\]
Here \(C\) normalizes the sum, by the same tail calculation for the log case. Indeed the weighted marginal utilities agree on positive leaves and are no larger at zeros. For \(n\ge2\) this relaxation is exact \emph{if and only if} \(Y_2\ge2Y_1\). Sufficiency follows from Lemma~\ref{conv} since later differences are nondecreasing. Necessity follows from the first inequality below. Thus for power utility the exact range of this relaxation is \(t^{1/(1-\alpha)}\ge2\). In that range the normalized formula is
\[
 Y_k=\frac{2^nB\,s^k}{(1+s)^n-1}\quad(k\ge1),\qquad s=t^{1/(1-\alpha)}.
\]
Hartvigsen's equal-stake range is \(s\le n/(n-1)\) for favorable bets \cite[Example 2]{H}. For \(n>2\) there is an intermediate interval where neither prescription works.

\paragraph{Two action constraints.}
For \(n\ge3\), fair averaging on the final two or three bets following initial losses gives
\[
 G_1=y_3-y_1-y_2\ge0,\quad
 G_2=y_5+y_6+y_7-y_1-y_2-y_3-3y_4\ge0.
\]
Indeed the remaining required action after initial losses equals the node wealth. The excesses on the suffixes \(10\) and \(100\) are \(G_1/2\) and \(G_2/4\), respectively. For example, on suffix \(100\), twice the initial stake of the suffix, less the final wealth \(y_4\), equals the excess. The first inequality also holds for \(n=2\).

\paragraph{A global certificate.}
In the next two examples \(G_1=G_2=0\). Write \(r_j=t^{k(j)-1}U'(y_j)\) for \(j>0\), allowing a common positive rescaling. For candidates with all \(y_j>0\) for \(j>0\), it suffices to check feasibility and
\[
 r_1=r_2,\quad r_5=r_6=r_7,\quad
 r_1+r_3=r_4+r_5,\quad r_1\ge r_3,\quad r_4\ge r_5, \qquad r_j=\frac{r_4+3r_5}{4}\quad(j\ge8).
\]
In fact, with \(\lambda=(r_4+3r_5)/4\), \(\mu_1=(r_1-r_3)/2\), \(\mu_2=(r_4-r_5)/4\), the rescaled gradient on the positive-index leaves is \(\lambda\mathbf{1}-\mu_1\nabla G_1-\mu_2\nabla G_2\). Its inner product with any feasible displacement is nonpositive. Strict concavity therefore certifies the unique optimum.

\paragraph{Radicals.}
We allow field operations and arbitrary roots, including complex intermediate values. For each obstruction polynomial below, squarefree modular factor degrees give cycle lengths by Dedekind's theorem \cite[Thm.~8.23]{ANT}. At the primes used below the leading coefficient is a unit after clearing denominators. For a degree-\(m\) polynomial \(f\) with leading coefficient \(a\), the monic polynomial \(a^{m-1}f(X/a)\) has the same factor degrees there. The factor of full degree gives transitivity. The group also contains an \((m-1)\)-cycle in degree \(m\), and cubing a permutation with cycles of lengths 2 and 3 gives a transposition. Double transitivity then gives \(S_m\). For \(m\ge5\) no root is obtainable by radicals, since otherwise the normal closure of its radical tower would have solvable group \cite[Thm.~3.28 and Section 5]{FT}.

\section{A quintic first wager for shifted logarithms}

\begin{theorem}\label{logth}
For \(n=4,\ B=A=4,\ p=3/5\) and \(U(y)=\log(1+y)\), the optimal first stake generates a quintic field with normal closure of group \(S_5\).
\end{theorem}

\begin{proof}
Use \(t=3/2\). Choose a real root \(x\in(1.92303891,1.92303892)\) of
\[
 F(X)=164836X^5-914312X^4-465039X^3+2000033X^2+1896995X+431775 .
\]
The endpoint signs are opposite. Set
\[
 z=\frac{-271208x^3+350202x^2+915005x+341475}{186354x^2+59835x-62175},
 \]
and put \(M=4x+3z+3\), \(N=72-8x-4z\).
Write \(a_1=2t+t^2\), \(a_2=(1+t)^3\). Take
\[
 (y_0,\ldots,y_4)=(0,x,x,2x,z),\qquad
 1+y_j=t^{k(j)-1}
 \begin{cases}
 M/a_1&5\le j\le7,\\
 N/a_2&8\le j\le15 .
 \end{cases}
\]
The first eight payoffs sum to \(8x+4z\), the last eight to \(64-8x-4z\), and both \(G_i\) vanish. The two stationarity identities are
\begin{align}
 \frac2{1+x}+\frac{2t}{1+2x}+\frac{4a_1}{M}-\frac{8a_2}{N}&=0,\\
 \frac1{1+z}+\frac{3a_1}{M}-\frac{4a_2}{N}&=0 .
\end{align}
These are obtained by differentiating the weighted log objective in \(x,z\) after the displayed allocation within each group. To check them directly, substitute the fraction for \(z\) and reduce both numerators modulo \(F\). Both remainders are zero. The second identity gives \(r_4+3r_5=4r_8\), and subtracting twice the second from the first gives \(r_1+r_3=r_4+r_5\).

Rational interval bounds give \(1.97755<z<1.97756\), \(r_1>r_3\), \(r_4>r_5\). All nonzero-index leaves are positive. Recursively taking half the difference of child means gives stakes above \(0.77\). The total stakes equal 4 on leaves \(0,\ldots,5\) and exceed \(4.05\) on the others. The certificate of Section~\ref{cert} applies.

The squarefree factor degrees of \(F\) modulo \(11,13,17\) are respectively
\((5),(1,4),(2,3)\). Thus \(F\) has group \(S_5\). The first stake is \(4-x-z/2\), approximately \(1.08818\). It is irrational, since a rational value would yield a polynomial of degree at most three in \(x\) with nonzero cubic coefficient after clearing the denominator. The prime degree of \(\Q(x)\) now gives the claim.
\end{proof}

\noindent The order of wins matters here. A single win on the first bet leaves \(y_8\), while one on the last leaves \(x\), and \(y_8>2.11>x\) by the same bounds.

\section{A sextic obstruction for power utility}

\begin{theorem}\label{powth}
For \(n=3,\ B=A=1,\ p=6/11\) and \(U(y)=y^{2/3}\), the optimal first stake cannot be obtained by radicals over \(\Q\). Over \(K=\Q(\sqrt[3]2)\) it generates a degree-six extension whose normal closure has group \(S_6\).
\end{theorem}

\begin{proof}
Put \(t=6/5\), \(d=\sqrt[3]2\). Choose \(u\in(0.98577792,0.98577793)\) solving
\[
 H(u)=(3+4u^3)(1+t/d-u)^3-t^3(2+t^3)u^3=0.
\]
The signs at the endpoints are positive and negative respectively, as follows using \(1.2599210498<d<1.2599210499\). Define
\[
 x=\frac{2u^3}{1+2u^3},\qquad z=2-2x,\qquad e=\frac{6-2x}{2+t^3}.
\]
Use these payoffs, in binary order,
\[
 y=(0,x,x,2x,z,e,e,t^3e).
\]
The entries sum to 8 and \(G_1=G_2=0\). For \(v=(1+t/d-u)/t>0\), the definitions and \(H(u)=0\) give \(u^3=x/z\) and \(v^3=x/e\). On rescaling the marginal utilities to \(r_1=1\) we get
\[
 (r_1,\ldots,r_7)=(1,1,t/d,u,tv,tv,tv).
\]
The required equality is \(1+t/d=u+tv\). The stated intervals give \(1>t/d\) and \(u>tv\). All stakes exceed \(0.28\). Action equals one on leaves 0 through 5, and exceeds \(1.17\) on the other two. This proves optimality.

Over \(\Q(d)\), reduce at the following degree-one primes. The indicated residues are simple roots of \(D^3-2\). Its discriminant \(-108\) is prime to each modulus, so none divides the index of \(\mathbb Z[d]\) in the ring of integers. Thus each residue defines a degree-one prime.
\[
\begin{array}{ccc}\toprule
 \text{prime}&d\bmod\mathfrak p&\text{squarefree factor degrees of }H\\ \midrule
 11&7&6\\
 17&8&1,5\\
 31&7&1,2,3\\ \bottomrule
\end{array}
\]
As usual one can clear denominators and rescale the variable to make the polynomial monic, since the leading coefficient is a unit at these primes. The group is \(S_6\) over \(\Q(d)\). From the first stake \(1-x\) one recovers \(u=\sqrt[3]{x/(2-2x)}\). A radical expression for the stake over \(\Q\) would thus give one for \(u\) over \(K\), a contradiction. In fact \(K(1-x)=K(u^3)\). This field differs from \(K\), since otherwise \(u\) would have degree at most three. It must be all of \(K(u)\), since a point stabilizer \(S_5\) is maximal in \(S_6\). Indeed a larger subgroup moves the chosen point and hence acts transitively, so has order at least \(6\cdot5!\).
\end{proof}

\paragraph{Two rounds.}
For either of these utility families, symmetry and concavity in the relaxation with \(G_1\ge0\) give payoffs \((0,x,x,4B-2x)\), \(0\le x\le B\). These are feasible by Lemma~\ref{conv}. Maximizing the resulting one-variable objective gives, for \(0<p<1\),
\[
 x=\begin{cases}
 \min\{B,4B/(2+t^{1/(1-\alpha)})\}&\text{power},\\
 \max\{0,\min\{B,(4B+(1-t)a)/(2+t)\}\}&\text{shifted log}.
 \end{cases}
\]
Here \(t=p/(1-p)\) also for \(p\le1/2\). In particular three rounds are minimal for the exponent \(2/3\).

\section{Why the logarithm needs four bets}

\begin{proposition}
For \(U(y)=\log(a+y)\), \(a>0\), and \(A=B\), the three-bet strategy can be computed by field operations, comparisons and square and cube roots.
\end{proposition}

\begin{proof}
The endpoints are immediate and \(p\le1/2\) gives equal stakes by Hartvigsen's theorem. For \(t>1\), maximize the weighted sum of logarithms over nonnegative leaves with \(y_0=0\), total \(8B\), \(G_1,G_2\ge0\) and \(y_7\ge2B\). The last inequality is the action requirement on prefix \(11\). Symmetry of this relaxation gives the form
\[
 (0,x,x,h,z,e,e,g),\qquad
 h\ge2x,\quad 2e+g\ge 2x+h+3z,\quad g\ge2B.
\]
At the optimum \(z\le e\le g\). If \(z>e\), moving a little wealth from \(z\) to the two \(e\) leaves improves the objective and preserves feasibility. If \(e>g\), move wealth from the \(e\) leaves to \(g\). The last-round child differences are nonnegative. At the preceding level this follows from \(x+h\ge x\) and \(e+g\ge z+e\). At the root it follows from \(z+2e+g\ge 2x+h\). Thus replication is legal. All four action requirements hold.

Here are details for computing this optimum. Enumerate which entries are zero and which of the three inequalities bind. On such a face set \(L=2x+h\), \(R=2e+g\). For fixed group sum, a binding \(h=2x\) or \(g=2B\) fixes its pair. A zero entry also fixes its pair. Otherwise the positive shifted payoffs within the pair are proportional to the per-leaf weights, by differentiation. Thus each pair is affine in its sum. A freely divided pair contributes a single logarithm of an affine function, up to a coefficient and an additive constant.

If the middle inequality binds then \(L=4B-2z\), \(R=4B+z\). The left pair contributes at most two variable logarithms, the right at most one, and \(z\) one. If it is slack, merge \(z\) with the right group and use \(L\) as parameter. With \(g\) fixed or free, all unfixed positive entries of that merged group divide their shifted sum proportionally, hence give at most one variable logarithm. Additional equalities may fix the parameter outright. In every case an interior optimum solves a derivative equation with at most four affine denominators, hence a polynomial of degree at most three. If the parameter varies, strict concavity along the affine line prevents an identically zero derivative. Boundary cases occur on the enumerated smaller faces. Select the feasible candidate whose gradient has nonpositive inner product with every displacement to a vertex of the relaxation. These tests use only field operations and comparisons because the derivative is rational and the vertices are obtained by linear systems.
\end{proof}

\paragraph{Reproducing the certificates.}
Both examples can be checked using integer arithmetic. In the indicated rational intervals, bound each sum and product by interval operations and take reciprocals only after excluding zero. For each parent with child means \(l,r\), record the stake \((r-l)/2\) and pass the mean \((r+l)/2\) up the tree. Cancel exact action equalities before bounding the remaining slacks. For a squarefree polynomial \(f\) modulo a prime \(\ell\), the degree of
\(\gcd(f,X^{\ell^i}-X)\) is the sum of degrees of the irreducible factors whose degrees divide \(i\). Thus the small factor patterns can also be checked by modular powering without finding the factors.

The ancillary script \texttt{verify.py} implements the rational checks, polynomial reductions and modular tests with SymPy \cite{Sympy}. The independent floating-point examples in \texttt{action.py} illustrate Theorem~\ref{main}. They are not used in the proofs.

\begingroup\small\raggedright

\endgroup
\end{document}